\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={A Short Solution of Hilbert's Fifth Problem}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\title[Hilbert's fifth problem]{A Short Solution of Hilbert's Fifth Problem}
\author{Luca Blanchi}
\date{December 25, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
We give a short proof that every second-countable Hausdorff locally Euclidean group is a Lie group. Averaging a first difference along a cyclic orbit gives a single estimate for two steps of the Gleason--Yamabe argument. It yields the triangle inequality up to a constant for the escape norm and controls the subgroup generated by all sufficiently small subgroups. In the absence of small subgroups, we construct local coordinates by projecting the translation orbit of a continuous function onto its finite-dimensional tangent space.
\end{abstract}
\maketitle

\section{Introduction}

We prove the classical theorem of Gleason and Montgomery--Zippin \cite{G,MZ}.

\begin{theorem}\label{main}
Every Hausdorff topological group whose underlying space is a finite-dimensional topological manifold admits a compatible smooth Lie group structure.
\end{theorem}

We take manifolds to be second countable. Following Gleason and Yamabe \cite{G,Y,YG}, we first treat locally compact groups with no small subgroups. We then show that every connected locally compact second-countable group has arbitrarily small compact normal subgroups with Lie quotients. In the locally Euclidean case these quotients suffice to rule out small subgroups.

The common estimate in the two steps is a form of the convolution argument in van den Dries and Goldbring \cite[Lemmas 5.1 and 5.2]{DG}. We keep the smoothing function fixed and vary the other factor. As in Tao \cite[Proposition 1.5.9]{Tao}, we measure the cost of a word by the sum of the escape norms of its letters. For a finite alphabet the infimum of the costs of words leaving a neighborhood is positive whenever such words exist. The averaging estimate gives a lower bound uniform in the alphabet, avoiding the bootstrap in Tao's proof. With equal costs the same estimate controls products of elements whose powers stay near the identity.

Gleason \cite{G} used weak limits of rescaled translation differences in $L^2(G)$ to construct one-parameter subgroups as limits of powers. See Cartan \cite[pp.~233--235]{C} and, for other treatments of limits of powers, Hirschfeld \cite{H} and Tao \cite{Tao}. Here a second-difference estimate gives relative compactness of the normalized differences in the supremum norm on $C_0(G)$. Projection onto the resulting tangent space is locally bi-Lipschitz on the orbit. We then apply the inverse function theorem to ordered products of one-parameter subgroups.

We use Haar measure, the compact spectral theorem, Arzel\`a--Ascoli and the Brouwer fixed point theorem. We include the compact group argument needed in Section~\ref{small}.

\section{Averaging along a cyclic orbit}

Throughout, $G$ is a locally compact second-countable Hausdorff group, hence metrizable. Write $1$ for its identity and $dy$ for a left Haar measure $\mu$. Put $L_g f(x)=f(g^{-1}x)$ and $\Delta_g=L_g-I$. For a bounded Borel function $\psi$ of compact support and $\eta\in C_c(G)$ the convolution
\[
 (\psi*\eta)(x)=\int_G\psi(y)\eta(y^{-1}x)\,dy
\]
is continuous with compact support, and $\Delta_g(\psi*\eta)=(\Delta_g\psi)*\eta$. We use supremum norms.

\begin{lemma}[Orbit averaging]\label{avg}
Fix a compact set $K$ and $\eta\in C_c(G)$. There are a constant $C$ and a function $\omega(V)\to0$ as symmetric neighborhoods $V$ shrink to $1$ with the following property. If $|\psi|\le1$, $\psi$ is Borel and vanishes outside $K$, and $q^j\in V$ for $0\le j<N$, then
\begin{equation}\label{average}
 \|\Delta_q(\psi*\eta)\|_\infty
 \le C/N+C\omega(V)\|\Delta_q\psi\|_\infty .
\end{equation}
\end{lemma}
\begin{proof}
Put $f=\Delta_q\psi$. The average telescopes to
\[
 \frac1N\sum_{j=0}^{N-1} L_{q^j}f=\frac{L_{q^N}\psi-\psi}{N}.
\]
After convolution with $\eta$ the right side has norm at most $2\mu(K)\|\eta\|_\infty/N$. This suffices for $N=1$. For $N\ge2$ and $V$ inside a fixed precompact neighborhood, $f$ is supported in a fixed compact set $K'$. For $0\le j<N$ we have
\[
 ((L_{q^j}f)*\eta-f*\eta)(x)
 =\int_{K'} f(y)\bigl(\eta(y^{-1}q^{-j}x)-\eta(y^{-1}x)\bigr)\,dy .
\]
As $V$ shrinks, $y^{-1}q^{-j}y$ tends uniformly to $1$ for $y\in K'$. Continuity of translations of $\eta$ in the supremum norm makes the difference in parentheses uniformly small. Averaging gives \eqref{average}. For larger $V$ use $\|f*\eta\|_\infty\le 2\mu(K)\|\eta\|_\infty\|f\|_\infty$.
\end{proof}

\section{Groups without small subgroups}

A group is \emph{NSS} if some identity neighborhood contains no nontrivial subgroup. Assume this until the end of Section~\ref{coords}. Choose a symmetric precompact open neighborhood $U$ of $1$ such that $\overline{U^3}$ contains no nontrivial subgroup. Put
\[
 n_U(g)=\min\{k\ge1:g^k\notin U\},\qquad e(g)=1/n_U(g),
\]
with $n_U(1)=\infty$ and $e(1)=0$. For every open neighborhood $V\subset U$ of $1$ there is a constant $C_V$ such that
\begin{equation}\label{compare}
 1/n_V(g)\le C_V e(g).
\end{equation}
Indeed, every element of $\overline U\setminus V$ has a positive power outside $\overline U$, and compactness bounds the required exponent by some $C_V$. Apply this to $g^{n_V(g)}$ if $n_V(g)<n_U(g)$. Thus $e(g)\to0$ exactly when $g\to1$. Also $e(a^{-1}ga)\le C e(g)$ uniformly for $a$ in any fixed compact set, by choosing $V$ so that $a^{-1}Va\subset U$ for all such $a$.

\begin{lemma}\label{escape}
There is a constant $c>0$ such that every finite word satisfies
\[
 \sum_{i=1}^k e(q_i)\ge c\,e(q_1\cdots q_k).
\]
\end{lemma}
\begin{proof}
Fix a finite symmetric alphabet $Q$ containing a nonidentity element. Give each letter $q$ cost $e(q)$ and each word the sum of its letter costs. Let $\delta$ be the infimum of the costs of words with product outside $U$. Powers of a nonidentity letter show that $\delta$ is finite, and the least positive letter cost bounds it from below.

Write $d_Q(x,U)$ for the infimum of the costs of words $w$ with $x=wu$ for some $u\in U$, taking the empty infimum to be infinite. The function
\[
 \psi(x)=(1-d_Q(x,U)/\delta)_+
\]
is Borel since strict sublevel sets of $d_Q$ are unions of open translates of $U$. It equals one on $U$ and vanishes outside $U^2$, since every word of cost less than $\delta$ lies in $U$. Adding a letter at the left gives $\|\Delta_q\psi\|_\infty\le e(q)/\delta$ for $q\in Q$.

Fix a nonnegative $\eta\in C_c(U)$ with $\eta(1)>0$ and put $\phi=\psi*\eta$. Then $\phi(1)\ge b>0$ for a fixed $b$, and $\phi$ vanishes outside $U^3$. Lemma~\ref{avg} with $N=n_V(q)$ for $q\ne1$, together with \eqref{compare}, gives
\[
 \|\Delta_q\phi\|_\infty\le C'_V e(q)+C\omega(V)e(q)/\delta
 \qquad(q\in Q).
\]
All constants are independent of $Q$. By compactness of $\overline{U^3}\setminus U$ there is a fixed $J$ such that every $g\notin U$ has a power $g^j\notin\overline{U^3}$ with $1\le j\le J$.

Choose a word of cost less than $2\delta$ with product $g\notin U$. Telescoping along $j$ copies of the word and using that translations are isometries gives
\[
 b\le\|\Delta_{g^j}\phi\|_\infty\le 2J(C'_V\delta+C\omega(V)).
\]
Choose $V$ so that $2JC\omega(V)<b/2$. This gives $\delta\ge c>0$ uniformly in $Q$. Now repeat any word with nonidentity product $g$ exactly $n_U(g)$ times. The resulting product leaves $U$, so its cost is at least $c$. Division by $n_U(g)$ proves the claim.
\end{proof}

Let $d_0(1,g)$ be the infimum of the costs of all words with product $g$, now allowing all letters in $G$. By Lemma~\ref{escape} and the one-letter word,
$c e(g)\le d_0(1,g)\le e(g)$. Symmetry and subadditivity give a compatible left-invariant metric $d_0(g,h)=d_0(1,g^{-1}h)$. By \eqref{compare}, conjugations by elements of a compact set are uniformly Lipschitz.

Set $\chi(x)=(1-d_0(1,x)/r)_+$ and $\varphi=\chi*\chi$, taking $r>0$ small enough that $\varphi$ is supported in $U$. Then $\varphi(1)>0$ and $\|\Delta_g\chi\|_\infty\le d_0(1,g)/r$. Define $F(g)=L_g\varphi-\varphi$ in the real Banach space $B=C_0(G,\mathbb R)$. We have
\begin{equation}\label{coc}
F(ab)=F(a)+L_a F(b),
\end{equation}
\begin{equation}\label{norm}
\|F(g)\|\asymp d_0(1,g),
\end{equation}
\begin{equation}\label{second}
\|\Delta_g F(h)\|\le C\|F(g)\|\|F(h)\|\qquad(g,h\text{ near }1).
\end{equation}
Convolution gives the upper bound in \eqref{norm}. For the lower bound use $\varphi(1)\le\|F(g^{n_U(g)})\|\le n_U(g)\|F(g)\|$ for $g\ne1$. For \eqref{second} put $f=\Delta_h\chi$ and write
\[
 \Delta_g(f*\chi)(x)=\int_G f(y)\bigl(\chi(y^{-1}g^{-1}x)-\chi(y^{-1}x)\bigr)\,dy.
\]
For small $h$ the support of $f$ lies in a fixed compact set. There the two factors are $O(d_0(1,h))$ and $O(d_0(1,g))$, respectively, by the uniform conjugation bound. Henceforth use the equivalent left-invariant metric
\[
 d(g,h)=\|F(g)-F(h)\|=\|F(g^{-1}h)\|,\qquad |g|=d(1,g).
\]

\section{Tangent vectors and coordinates}\label{coords}

Let $T\subset B$ consist of all limits
\[
 v=\lim_{j\to\infty} F(g_j)/t_j,\qquad g_j\to1,\quad t_j>0,\quad t_j\to0.
\]
The normalized differences $F(g)/|g|$ for $g\ne1$ near $1$ have common compact support and norm one. By \eqref{second} their differences under $L_h$ are bounded by $C|h|$ for small $h$. This gives equicontinuity, so the family is relatively compact by Arzel\`a--Ascoli.

\begin{lemma}\label{tangent}
The set $T$ is a finite-dimensional real vector space. For each $v\in T$ there is a unique continuous homomorphism $\alpha_v:\mathbb R\to G$ with
\begin{equation}\label{der}
 F(\alpha_v(t))=tv+O(t^2\|v\|^2)\qquad(t\to0).
\end{equation}
Every continuous one-parameter subgroup arises this way.
\end{lemma}
\begin{proof}
Take $g_j,t_j$ defining $v$. For $t$ in a sufficiently small fixed interval about zero, the powers $g_j^{\lfloor t/t_j\rfloor}$ lie in a compact neighborhood of $1$ for large $j$, since $|g_j|/t_j\to\|v\|$ and $|g^n|\le |n||g|$. Pass to a diagonal subsequence along which these powers converge for rational $t$. The bound
\[
 d(g_j^{\lfloor s/t_j\rfloor},g_j^{\lfloor t/t_j\rfloor})
 \le (|s-t|+t_j)|g_j|/t_j
\]
gives convergence throughout the interval to a continuous map. It is a local homomorphism since the two exponents for addition differ by at most one. Subdivision extends it uniquely to a homomorphism $\alpha_v$ on $\mathbb R$.

For small $g$ and $n\ge1$, telescoping \eqref{coc} gives
\[
 \|F(g^n)-nF(g)\|\le C n^2|g|^2,
\]
since $\|(L_g^k-I)F(g)\|\le k\|\Delta_gF(g)\|$. For negative $n$ use $F(g^{-1})=-L_{g^{-1}}F(g)$ and \eqref{second}. Passing to the limit gives \eqref{der}.

Two continuous homomorphisms with the same derivative under $F$ at zero coincide. For fixed $t$ their values at $t/n$ have distance $o(1/n)$. Taking $n$th powers multiplies this distance by at most $Cn$, by telescoping and the uniform Lipschitz bound for conjugations by the intermediate powers, which lie in a fixed compact set.

Conversely, let $\beta:\mathbb R\to G$ be a continuous homomorphism. For some $b>0$ the powers of $\beta(t)$ up to order $\lfloor b/|t|\rfloor$ lie in $U$, so $|\beta(t)|=O(|t|)$. Thus $F(\beta(t))/t$ has relatively compact range near zero. For any limit $v$ along $t_j\downarrow0$, the construction with $g_j=\beta(t_j)$ gives $\alpha_v=\beta$. Equation~\eqref{der} shows that all such limits agree.

Rescaling time gives scalar multiples in $T$, and \eqref{coc} gives $F(\alpha_v(t)\alpha_w(t))/t\to v+w$ as $t\downarrow0$. The space $T$ is closed by diagonal selection. Indeed, for $v_j\to v$ in $B$ with $v_j\in T$, choose $g_j,t_j$ with $|g_j|,t_j<1/j$ and $\|F(g_j)/t_j-v_j\|<1/j$. Its unit sphere is therefore compact, being closed in the compact closure of the normalized differences. Hence $T$ is finite-dimensional.
\end{proof}

Choose a bounded projection $P:B\to T$, for instance using finitely many point evaluations spanning $T^*$. Put $p(g)=PF(g)$. Relative compactness and the definition of $T$ give
\begin{equation}\label{proj}
 F(g)=p(g)+o(|g|)\qquad(g\to1),
\end{equation}
since every limit of $F(g)/|g|$ belongs to $T$. To compare two nearby points $g,h$, put $k=g^{-1}h$. Then
\[
 p(h)-p(g)=p(k)+P\Delta_g F(k),\qquad \|P\Delta_g F(k)\|\le C|g||k|.
\]
Together with \eqref{proj} this makes $p$ bi-Lipschitz onto its image near $1$. If $T=0$, the group is discrete.

For $a\in G$ define $\operatorname{Ad}_a v$ by
$a\alpha_v(t)a^{-1}=\alpha_{\operatorname{Ad}_a v}(t)$.
This respects scalars. For additivity, $\alpha_v(t)\alpha_w(t)$ and $\alpha_{v+w}(t)$ have distance $o(t)$ as $t\downarrow0$. Conjugating preserves this estimate, so \eqref{coc} gives additivity. We obtain a representation on $T$. To check continuity, observe that
\[
 F(aga^{-1})-F(g)=\Delta_a F(g)+L_a\Delta_g F(a^{-1}).
\]
Put $g=\alpha_v(t)$, divide by $t$ and let $t\to0$. By \eqref{second}, $\|\operatorname{Ad}_a-I\|\le C|a|$ near $1$.

Choose a basis $v_1,\ldots,v_D$ of $T$, identify $T$ with $\mathbb R^D$ and put
\[
 E(x)=\prod_{i=1}^D\alpha_{v_i}(x_i),\qquad
 S_i(x)=\prod_{j=i+1}^D\alpha_{v_j}(x_j),
\]
with factors in increasing order. Since $E(x+se_i)=E(x)S_i(x)^{-1}\alpha_{v_i}(s)S_i(x)$, we get
\[
 \partial_i(p\circ E)(x)=P L_{E(x)}\operatorname{Ad}_{S_i(x)^{-1}}v_i .
\]
These derivatives are continuous by strong continuity of translations on $B$, and at zero they form the chosen basis. The inverse function theorem applies to $p\circ E$. Choose an open parameter neighborhood on which $p\circ E$ is a $C^1$ diffeomorphism onto an open set $W$ and $E$ takes values in an open neighborhood $O$ where $p$ is injective. Its image under $E$ is then $O\cap p^{-1}(W)$, and $E$ is a homeomorphism onto this open set.

Write $J(x)$ for the matrix with columns $\operatorname{Ad}_{S_i(x)^{-1}}v_i$. It is invertible near zero. The same derivative calculation with $2D$ factors shows that $(x,y)\mapsto p(E(x)E(y))$ is $C^1$. Composing with $(p\circ E)^{-1}$ gives the $C^1$ local multiplication $z=m(x,y)$ defined by $E(z)=E(x)E(y)$.

To obtain smoothness, factor the relative increment as
\[
 E(x)^{-1}E(x+h)=\prod_{i=1}^D S_i(x)^{-1}\alpha_{v_i}(h_i)S_i(x).
\]
By \eqref{coc} and \eqref{der} its image under $F$ is $J(x)h+o(\|h\|)$. Conjugating each factor by a fixed $a$ replaces $J(x)$ by $\operatorname{Ad}_a J(x)$. The relative increment of $E(x)E(y)$ is the increment at $x$ conjugated by $E(y)^{-1}$ times the increment at $y$. Comparing with the increment at $z$ gives
\begin{equation}\label{diff}
 J(z)\,dm=\operatorname{Ad}_{E(y)^{-1}}J(x)\,dx+J(y)\,dy .
\end{equation}

Each continuous matrix homomorphism $M(t)=\operatorname{Ad}_{\alpha_{v_i}(t)}$ is smooth. Indeed, $A=\int_0^\epsilon M(s)\,ds$ is invertible for small $\epsilon>0$, and $M(t)A=\int_t^{t+\epsilon}M(s)\,ds$. Differentiation gives $C^1$ regularity and iteration gives smoothness. Thus $J(x)$ and $\operatorname{Ad}_{E(y)^{-1}}$ are smooth. Equation~\eqref{diff} now upgrades $m$ inductively to $C^\infty$. Local inversion is smooth by the implicit function theorem applied to $m(x,y)=0$.

Left translates of a sufficiently small chart give a smooth atlas. At an overlap $aE(x_0)=bE(y_0)$ the transition sends $E(x)$ to $E(y_0)E(x_0)^{-1}E(x)$ in local coordinates. Each $\alpha_v$ is differentiable at zero in these coordinates by \eqref{der} and the $C^1$ inverse of $p\circ E$. Differentiating $\alpha_v(t+s)=\alpha_v(t)\alpha_v(s)$ in $s$ at zero gives a smooth differential equation, hence smoothness near zero and then in translated charts. Conjugation by any fixed $a$ is smooth near $1$ since
\[
 aE(x)a^{-1}=\prod_{i=1}^D\alpha_{\operatorname{Ad}_a v_i}(x_i).
\]
Together with local multiplication and inversion this gives smooth group operations in all translated charts. Finally, a continuous homomorphism between two such groups sends the coordinate one-parameter subgroups to smooth one-parameter subgroups. We have proved the following result.

\begin{theorem}\label{nss}
Every locally compact second-countable NSS group is a Lie group. Continuous homomorphisms between groups equipped with these structures are smooth.
\end{theorem}

\section{Small subgroups}\label{small}

We drop the NSS assumption. For a symmetric neighborhood $V$ of $1$ put
\[
 Q[V]=\{g\in G:g^k\in V\text{ for every }k\in\mathbb Z\}.
\]
We first control products of bounded length relative to the first exit time, then remove the length restriction. We follow Tao \cite[Sections 1.5.4--1.5.5]{Tao} in using two successive exit times. For the subgroup trapping property see also van den Dries and Goldbring \cite[Lemma 7.1]{DG}.

\begin{lemma}[Finite trapping]\label{finite}
Given a symmetric precompact open neighborhood $U$ of $1$ and an integer $m\ge1$, there is a symmetric neighborhood $V$ of $1$ such that if $1\in Q=Q^{-1}\subset Q[V]$ and $Q^n\subset U$ for some positive integer $n$, then $Q^{mn}\subset U^3$.
\end{lemma}
\begin{proof}
Let $\psi(x)$ be the largest of the numbers $1-j/n$ for $0\le j\le n$ with $x\in Q^jU$, or zero if there is none. The sets $Q^jU$ are open, so $\psi$ is Borel. It equals one on $U$, vanishes outside $U^2$ and satisfies $\|\Delta_q\psi\|_\infty\le1/n$ for $q\in Q$. Fix a nonnegative $\eta\in C_c(U)$ with $\eta(1)>0$ and put $\phi=\psi*\eta$. Again $\phi(1)\ge b>0$ and $\phi$ vanishes outside $U^3$. All powers of $q$ lie in $V$, so letting $N\to\infty$ in \eqref{average} gives $\|\Delta_q\phi\|_\infty\le C\omega(V)/n$. For $g\in Q^{mn}$ we get $\|\Delta_g\phi\|_\infty\le Cm\omega(V)<b$ upon shrinking $V$. Thus $g\in U^3$.
\end{proof}

We recall the part of the Peter--Weyl theorem needed below. If $H$ is compact and $1\ne h\in H$, there is a continuous finite-dimensional unitary representation $\rho$ of $H$ with $\rho(h)\ne I$. Indeed, convolution $f\mapsto f*\eta$ on $L^2(H)$ with a continuous real symmetric kernel is compact, self-adjoint and commutes with left translations. Choose a continuous $f$ with $L_hf\ne f$. For nonnegative symmetric $\eta$ of integral one supported sufficiently near $1$, we have $L_h(f*\eta)\ne f*\eta$ by uniform approximation. If $L_h$ fixed every eigenspace for a nonzero eigenvalue pointwise, it would fix the closure of the range pointwise by the compact spectral theorem. The action on one such eigenspace therefore separates $h$ from $1$ and is continuous by strong continuity of translations.

By compactness, a finite direct sum of these representations has kernel inside any prescribed identity neighborhood in $H$. Also the operator-norm ball of radius one about $I$ in a unitary group contains no nontrivial subgroup, since each eigenvalue $\lambda\ne1$ has a power with $|\lambda^k-1|\ge1$.

\begin{lemma}[Subgroup trapping]\label{trap}
For every neighborhood $U$ of $1$ there is a symmetric neighborhood $V$ of $1$ such that the closed subgroup generated by $Q[V]$ is compact and contained in $U$.
\end{lemma}
\begin{proof}
Suppose otherwise. Choose a symmetric precompact open neighborhood $D$ with $\overline D\subset U$ and compact symmetric neighborhoods $K_j\subset D$ shrinking to $1$. Put $Q_j=Q[K_j]$. Some finite product in $Q_j$ leaves $D$, since otherwise the closed subgroup generated by $Q_j$ lies in $\overline D$. Let $n_j$ be the largest integer with $Q_j^{n_j}\subset D$. Then $n_j\to\infty$.

The compact sets $Q_j^{n_j+1}$ lie in a fixed compact set. Pass to a subsequence converging in Hausdorff distance to a compact set $A$, using any compatible metric on that set. Such a subsequence exists by taking finite nets and a diagonal subsequence. We have $h\in A\setminus D$ for some $h$. For each fixed $k\ge1$, Lemma~\ref{finite} with $m=2k$ gives $Q_j^{k(n_j+1)}\subset D^3$ for large $j$. Thus $A^k\subset\overline{D^3}$ for every $k$, and the closed subgroup $H$ generated by the symmetric set $A$ is compact.

Choose a continuous finite-dimensional unitary representation $\rho$ of $H$ with $\rho(h)\ne I$. Fix $\epsilon>0$ with $4\epsilon<1$ and $\epsilon<\|\rho(h)-I\|$. In $H$ put
\[
 C=\{u:\|\rho(u)-I\|\le\epsilon\},\qquad
 B_1=\{u:\|\rho(u)-I\|\ge4\epsilon\}.
\]
Since $C^3\cap B_1=\varnothing$ and $h\notin C$, compactness and continuity of multiplication give a symmetric precompact open neighborhood $O$ of $C$ in $G$ with $\overline O^{\,3}\cap B_1=\varnothing$ and $h\notin\overline O$.

For large $j$ some element of $Q_j^{n_j+1}$ lies outside $O$. Let $r_j$ be the first exponent with $Q_j^{r_j}\not\subset O$ and take $g_j\in Q_j^{r_j}\setminus O$. Then $r_j\to\infty$. Since $r_j\le n_j+1$ and $1\in Q_j$, we have $g_j\in Q_j^{n_j+1}$. Passing to a subsequence gives $g_j\to g\in A\setminus O$, so $\rho(g)\ne I$. Choose $k\ge1$ with $\|\rho(g^k)-I\|\ge1$. But Lemma~\ref{finite} with $U=O$, $m=2k$ and $n=r_j-1$ gives $g_j^k\in O^3$ for large $j$ since $kr_j\le2k(r_j-1)$. This contradicts $g^k\in B_1$.
\end{proof}

\begin{theorem}\label{quot}
Every identity neighborhood in a locally compact second-countable group $G$ contains a compact subgroup $N$ normal in an open subgroup $G'$ such that $G'/N$ is a Lie group. If $G$ is connected, $G'=G$.
\end{theorem}
\begin{proof}
By Lemma~\ref{trap} choose $V$ so that $H=\overline{\langle Q[V]\rangle}$ is compact and lies in the prescribed neighborhood. Choose a continuous finite-dimensional unitary representation $\rho$ of $H$ with kernel $N\subset V$, taking $V$ open. Choose a symmetric open neighborhood $W$ of $1$ so small that $WNW\subset V$ and $\rho(H\cap WNW)$ lies in the open ball of radius one about $I$. This is possible by compactness of $N$.

Every subgroup in $V$ lies in $H$. Hence for $w\in W$ the subgroup $wNw^{-1}$ lies in $H\cap WNW$ and has trivial image under $\rho$. Applying this also to $w^{-1}$ shows that $W$ normalizes $N$. The subgroup $G'$ generated by $W$ and $N$ is open. For the quotient map $q:G'\to G'/N$, any subgroup inside $q(W)$ has preimage in $WN\subset V$, hence in $H$, with trivial image under $\rho$. Its preimage is therefore $N$. Thus $G'/N$ is NSS and Theorem~\ref{nss} applies.
\end{proof}

\section{The locally Euclidean case}

\begin{proof}[Proof of Theorem~\ref{main}]
We follow the inverse limit argument of Tao \cite[Section 1.6.3]{Tao}. First suppose $G$ connected of manifold dimension $n$. By Theorem~\ref{quot} take decreasing compact normal subgroups $N_i$ shrinking to $1$ with $G_i=G/N_i$ Lie. To make the sequence decreasing, take finite intersections. The quotient by an intersection maps continuously and injectively into the corresponding finite product of NSS groups, so is itself NSS.

Write $q_i:G\to G_i$ for the quotient maps. The natural map $G\to\lim_{\leftarrow} G_i$ is a homeomorphism. Indeed, a compatible tuple gives nested compact cosets with exactly one common point. For any identity neighborhood $U$, choose $i$ and an open neighborhood $V$ of $1$ with $VN_i\subset U$. Then $q_i(V)$ is open with preimage $VN_i$, proving continuity of the inverse.

The bonding maps $G_{i+1}\to G_i$ are continuous open surjective homomorphisms, hence smooth by Theorem~\ref{nss}. Their differentials at the identity are surjective since the rank is constant by translation and the constant rank theorem would otherwise contradict openness. Fix $i$ and lift a basis of the tangent space at the identity of $G_i$ successively to compatible tangent vectors in all $G_j$ for $j\ge i$. The corresponding one-parameter subgroups are compatible by uniqueness. Their inverse limits are continuous one-parameter subgroups of $G$. Taking products in the order of the basis gives a continuous local section $\sigma:W\to G$ of $q_i$ on a coordinate neighborhood in $G_i$, with $\sigma(1)=1$. Thus
\begin{equation}\label{product}
 W\times N_i\longrightarrow q_i^{-1}(W),\qquad (x,k)\longmapsto\sigma(x)k
\end{equation}
is a homeomorphism with inverse $g\mapsto(q_i(g),\sigma(q_i(g))^{-1}g)$.

We show that $d_i=\dim G_i\le n$. Restrict the section to a small closed coordinate ball whose image lies in a chart of $G$. In coordinates we have a continuous map $s$ from the closed unit ball of $\mathbb R^{d_i}$ into $\mathbb R^n$ and a continuous map $f$ from an open neighborhood of its image to $\mathbb R^{d_i}$ with $f\circ s=\mathrm{id}$. Using a cutoff and convolution, approximate $f$ on this compact image by a smooth map $\widetilde f$ with uniform error less than $1/2$. For $\|y\|<1/2$ the map $x\mapsto y+x-\widetilde f(s(x))$ takes the closed unit ball into itself. Its Brouwer fixed point gives $\widetilde f(s(x))=y$. If $d_i>n$, the image of $\widetilde f$ has $d_i$-dimensional measure zero, as one sees by subdividing compact cubes on which it is Lipschitz. This is a contradiction.

The nondecreasing integers $d_i$ therefore stabilize. Fix $i$ beyond stabilization. For $j\ge i$ the kernels of $G_j\to G_i$ are compact and discrete by the submersion theorem, hence finite. Every connected subset of $N_i$ projects to a point in each of these kernels. The projections separate points, so $N_i$ is totally disconnected. By \eqref{product} and local connectedness of $G$, projecting a connected open neighborhood of $(1,1)$ onto $N_i$ gives a connected open neighborhood of $1$. Thus $N_i$ is discrete and finite. Choose an identity neighborhood in $G$ meeting $N_i$ only at $1$ and mapping into an NSS neighborhood of $G_i$. Every subgroup in it is trivial.

Finally the identity component of a locally Euclidean group is open. The connected case therefore gives NSS for $G$, and Theorem~\ref{nss} completes the proof.
\end{proof}

\end{document}